\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr}
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Arithmetic products and the critical measure of planar projections},pdfauthor={Axel Hu (sponsor)},pdfsubject={Independent self-similar laws, radial projections and a difference-set criterion}}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}Arithmetic products and critical projections}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\base}{https://github.com/AxelHu/math-research}
\newcommand{\pinned}{00f485bc6e1b5adb3c359e3415c59ddf3c77cc83}

\newcommand{\proofsrc}[2]{\href{\base/blob/\pinned/#1}{#2}}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}#1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    30 December 2026\par}
  \vskip 3pt
  {\small\sffamily\color{ink}Research, writing and Lean formalization by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\cH}{\mathrm H}
\newcommand{\cI}{\mathrm I}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\dd}{\dim_{\mathrm H}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Cal}{\mathcal C}
\newcommand{\Om}{\Omega}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}

\newcommand{\Iset}{\mathcal I}

\newcommand{\Crit}{\mathsf H}

\newcommand{\pt}[2]{\hyperref[#1]{#2}}

\begin{document}
\paperhead{Arithmetic products and the critical measure\\[2pt] of planar projections}
\begin{abstract}
Which projections of a fractal retain positive measure at its own dimension?
For a noncollinear planar set $K$ of dimension $0<s\le1$, generated by
strongly separated homotheties with a common positive ratio, we prove that
almost every projection has positive $\HH^s$ measure exactly when
$\dd(K-K)\le1$. The difference system may overlap. For the four-corner
Cantor set the sharp cutoff is $1/9$, with equality on the positive side.
We also determine which single slopes work simultaneously up to a given ratio.

The supercritical obstruction comes from absolute continuity of directions
from a fixed center. We prove a general theorem for analytic observations
of independent real self-similar variables. It implies absolute continuity
of their arithmetic product above total dimension one unless a factor
vanishes identically. Arbitrary overlaps and signed contractions are
allowed. For the four-corner problem we give direct proofs of the critical
and exceptional-direction steps using a common finite-word argument.
\end{abstract}
\begingroup
\setlength{\parskip}{0pt}
\renewcommand{\contentsname}{Contents}
\tableofcontents
\endgroup
\medskip
\noindent\textbf{Reading guide.} The projection results are
\pt{corners}{Theorem~\ref*{corners}} and
\pt{planar}{Theorem~\ref*{planar}}. Their proofs occupy
Sections~\ref{ip}--\ref{general} and use \pt{examples}{Corollary~\ref*{examples}}
for product sets. The proof of the analytic theorem starts in
Section~\ref{clocks}. Appendix~\ref{homog} gives a separate radial argument
for homogeneous planar systems.
\clearpage

\section{Introduction}\label{intro}
The product of two real numbers and the slope of a line through two points
both involve nonlinear observations of independent coordinates. The link
with critical Hausdorff measure is less immediate. A projection identifies
two points precisely when its kernel contains a nonzero difference.
Thus a question about almost every linear map on a fractal leads to a
question about a \emph{single} radial map on its difference set. We develop
the two sides of this link together.

\subsection{Independent coordinates}
A self-similar probability on the line is the law of the limit of independent compositions of maps $x\mapsto b_a+\rho_a x$, on a finite alphabet with positive probabilities and $0<|\rho_a|<1$. Letters are composed in written order, with the rightmost acting first. We allow arbitrary overlaps, including exact coincidences. We use natural logarithms, Shannon entropy $\cH$, mutual information $\cI$ and the coordinatewise grid $[x]_t=\floor{e^t x}$, with $[x]=[x]_0$. Put
\[
        s(\nu)=\liminf_{t\to\infty} t^{-1}\cH([Z]_t),
                 \qquad Z\sim\nu.
\]
For self-similar probabilities this is the almost sure local dimension by exact dimensionality \cite{FH}. Grid and ball exponents agree almost surely along dyadic scales. Indeed, the probability that the mass of neighboring cells exceeds the mass of the occupied cell by a factor $2^{\eps n}$ is $O(2^{-\eps n})$. Grid information divided by depth is uniformly integrable on bounded supports by counting cells. Bounded changes of depth cost bounded entropy. The proof below works directly with $s$.

\begin{thm}[Arithmetic products]\label{products}
Let $X_1,\ldots,X_k$ be independent with real self-similar laws $\mu_i$. Suppose no $X_i$ is identically zero and
\[
                          \sum_i s(\mu_i)>1.
\]
Then $\prod_i X_i$ has an absolutely continuous distribution. If $E_i$ are real self-similar sets, none equal to $\{0\}$, and $\sum_i\dd E_i>1$, then
$\{\prod_i x_i:x_i\in E_i\}$ has positive Lebesgue measure.
\end{thm}

These statements give Conjectures 4.6 and 4.5, respectively, of Banaji and Yu \cite{BY}, with the necessary zero-singleton proviso for the set statement. In their measure question the supports are positive and the exponents are correlation dimensions. Jensen's inequality bounds these by $s$. For independent copies we use
$\sum_j\pr([X_i]_t=j)^2\le\pr(|X_i-X_i'|\le e^{-t})$. Their quantitative Fourier estimates give sufficient conditions for positive measure above a higher threshold for two copies of the same set. Whether the product set contains an interval is a separate question.

\subsection{An analytic observation}
 Let $\mu=\prod_{i=1}^k\mu_i$, where the $\mu_i$ are non-point real self-similar probabilities, and write $E=\R^k$, $X=\supp\mu$.
Let $\Om\subset E$ be connected open meeting $X$, $1\le r<k$, and $F\colon\Om\to\R^r$ real analytic. The hypothesis is
\begin{equation}\label{rank}
 \max_{x\in\Om}\rk(dF_x|_V)=\min(r,\dim V)
                         \qquad\text{for every linear subspace }V\le E .
\end{equation}

\begin{thm}\label{main}
Under \eqref{rank}, if $\sum_i s(\mu_i)>r$ then $F_*(\mu|_\Om)$ is absolutely continuous. Up to null codes one can partition the addresses mapping into $\Om$ into countably many product cylinders, on each of which the image law has a density in $L^{1+\eta}$ for some $\eta>0$ depending on the cylinder.
\end{thm}

For $r=1$, condition \eqref{rank} just says the gradients span $E$.
For multiplication it holds since the partial derivatives are distinct monomials. Discarding nonzero constant factors proves the measure assertion of Theorem~\ref{products}. For the set assertion one can choose self-similar probabilities on the sets with $s$ as close to their dimensions as desired. Indeed for large $t$ choose a maximal $e^{-t}$-separated subset of a non-singleton attractor, of cardinality $N_t$. Choose addresses for these points and stop when the contraction first drops to $e^{-t-C}$ or less, with fixed $C$ large. The resulting cylinders have diameter at most $e^{-t}/4$, and contractions at least $e^{-t-O(1)}$. For the uniform law on the subsystem the first $j$ words can be read from the grid at depth $j(t+O(1))$ by separation, giving $s\ge\log N_t/(t+O(1))$. Since $\liminf t^{-1}\log N_t\ge\dd E_i$, the assertion follows.

\begin{cor}\label{examples}
In the non-point setting above, if $\sum_i s(\mu_i)>1$, distance to \emph{every} fixed center pushes $\mu$ to an absolutely continuous law. If $\sum_i s(\mu_i)>k-1$, the same holds for radial projection from every center, relative to surface measure. More generally if $A$ is an $r\times k$ matrix with every $r$ columns independent and $\sum_i s(\mu_i)>r$, then the joint law of
\[
                   A\big((X_i-c_i)^2\big)_{i=1}^k
\]
is absolutely continuous for every $c\in E$.
\end{cor}
\begin{proof}
For the last assertion apply Cauchy--Binet to the restriction to an arbitrary $r$-plane. Some minor of a frame is nonzero. Its monomial in the factors $x_i-c_i$ has nonzero coefficient. This suffices for \eqref{rank} by extending smaller subspaces and restricting bigger ones. Taking a square root gives the distance assertion since squaring is locally Lipschitz on the target. For directions use affine charts with nonvanishing denominator, on half-spaces. The kernel of the differential is the ray direction, which traverses an open set of directions. A proper subspace cannot contain them all. Points are null, also a consequence of Lemma~\ref{sublevel} below.
\end{proof}

\subsection{Critical measure of projections}
Write $p_\theta(x,y)=x\cos\theta+y\sin\theta$. Directions are taken
modulo $\pi$, with angular length as reference measure. The sign
change of the output under a different representative has no effect on
any measure in this paper. On the finite slope chart we can use
$\pi_t(x,y)=x+ty$, $t=\tan\theta$, since this changes the output by a
nonzero scalar and preserves null sets in the parameter in both directions.
For a compact plane set $K$ write
\[
 \Iset(K)=\{\theta:p_\theta|_K\ \text{is not injective}\}.
\]
For $0<d\le1/4$ let $K_d=dK_d\cup(1-d+dK_d)$ be the nonempty compact
attractor and put
\[
 C_d=K_d\times K_d,\qquad s_d=\frac{\log4}{\log(1/d)}=\dd C_d,\qquad
 \Crit(d,t)=\HH^{s_d}(K_d+tK_d).
\]

\begin{thm}[Four corners]\label{corners}
For each fixed $0<d\le1/4$,
\begin{equation}\label{answer}
 \HH^{s_d}(p_\theta C_d)>0\quad\text{for almost every }\theta
       \quad\Longleftrightarrow\quad d\le1/9 .
\end{equation}
For $1/9<d<1/4$, both the positive and the zero alternatives occur on
sets of directions of positive length. At $d=1/4$ the measure vanishes
almost everywhere. For $d>1/9$ every open arc meeting $\Iset(C_d)$
contains a positive length set of directions with zero critical measure.
\end{thm}

Now allow $d$ to vary and fold the slope by symmetry to $0\le t\le1$.
The answer changes when we ask for one direction to work for a whole family.

\begin{prop}[One slope for all ratios]\label{swap}
For $0<r\le1/4$ and $0\le t\le1$,
\[
 \big[\Crit(d,t)>0\ \text{for every }0<d\le r\big]
   \quad\Longleftrightarrow\quad
 \frac{r}{1-2r}\le t\le1-2r.
\]
In particular, the simultaneous good slopes up to $1/9$ form
$[1/7,7/9]$. For every folded slope outside the stated interval there is
a ratio in $(0,r]$ with an exact coincidence of two distinct finite words.
\end{prop}

Equation~\eqref{answer} answers Mattila's Problem~1
\cite[p.~39]{Mattila}. See also Peres, Simon and Solomyak
\cite[Example 6.1]{PSS} and Liang's account \cite[\S1]{Liang}.
The projected dimension is $s_d$ almost everywhere by Marstrand's
theorem. The finer question of positive measure was known below
$1/9$, and failure of almost-everywhere positivity for $1/6<d<1/4$
is due to Peres, Simon and Solomyak. At $1/4$ the conclusion follows
also from pure unrectifiability and the Besicovitch--Federer
projection theorem. The range left in \cite[p.~39]{Mattila}
was $1/9\le d\le1/6$.

Liang \cite[Theorem 1.1]{Liang} gives an interval in the quotient set of the
difference Cantor set for $\delta<d<1/4$, where
$\delta=0.15512498\ldots$ is the root in $(1/9,1/6)$ of
$1-7d+3d^2+4d^3-2d^4-d^5$. The new range there is
$\delta<d\le1/6$. Our proof of \eqref{answer} works throughout the
range and uses no interval theorem. Existence of an interval in the
quotient for all $d>1/9$ is a stronger question.

\subsection{A criterion in terms of the actual difference set}
The role of nine becomes transparent in a larger class. A homogeneous
planar system below consists of maps $z\mapsto a_i+d z$ with one
$0<d<1$, without rotations. Strong separation means that the first
generation images of the attractor are pairwise disjoint.

\begin{thm}[Difference-set criterion]\label{planar}
Let $K\subset\R^2$ be a noncollinear attractor of a homogeneous,
strongly separated system, with $0<s=\dd K\le1$. Put $D=K-K$ and
$T=\dd D$. Then
\begin{align}
 \dd\Iset(K)&=\min\{1,T\},\label{idir}\\
 |\Iset(K)|=0 &\quad\Longleftrightarrow\quad T\le1,\label{ilen}\\
 \HH^s(p_\theta K)>0\ \text{for almost every }\theta
    &\quad\Longleftrightarrow\quad T\le1.\label{crit-general}
\end{align}
Outside $\Iset(K)$ every projection has positive finite critical
measure. On $\Iset(K)$ this measure is zero almost everywhere. If
$T>1$, every open arc meeting $\Iset(K)$ intersects it in positive
length. No separation hypothesis is placed on the difference system.
\end{thm}

Here and below $|\cdot|$ on directions denotes angular length.
In particular the equality case $T=1$ gives a full-dimensional
collision set of length zero. The dimensional statement \eqref{idir}
is an application of B\'ar\'any's nonlinear projection theorem
\cite[Theorem 2.7]{Barany}. The almost-everywhere conclusion on
$\Iset(K)$ is the classical intersection-parameter mechanism
\cite{PSS,Eroglu}. We include a proof in order to expose the extra
information needed at the endpoint. For products of digit sets,
Corollary~\ref{examples} supplies the supercritical step. For a general
homogeneous set a separate argument using
Shmerkin and Solomyak \cite{SS} supplies it.

\paragraph{Organization of the analytic proof.}
We reserve independent translations conditional on a sequence of
finite labels specifying the signed contractions. This combines sparse
convolution \cite{SS} with a conditional form of the exchange method
from the exact overlaps problem \cite{KK,O,EO}. An Erd\H os--Kahane
argument bounds the exceptional frequencies for the sparse part. For
the remaining random measures we need a lower entropy bound on the
\emph{linear} images at typical base points with all labels given.
We adapt the moving-observer and common-subspace arguments of \cite{OP}
to independent clocks with arbitrary relations. The estimate gives a
one-scale mass bound after deleting an exponentially small amount of
mass. Summation of localized frequency bands in $L^1$ works even for
small deletion exponents. Section~\ref{weights} weakens the rank
hypothesis and gives sharp thresholds off equality for joint monomials.

Algom, Rodriguez Hertz and Wang \cite{ARHW} localize using $L^1$
Littlewood--Paley norms in a setting with nonlinear dynamics. In the
product problem even a logarithmic change of coordinates on positive
intervals leaves systems smoothly conjugate to similarities. The
variation we use comes from the observer. See also Jin and Sahlsten
\cite{JS1,JS2} for $L^1$ smoothing under rotation or Diophantine
conditions. The analytic part develops the results of \cite{Base}
and is included here with its proofs.

\section{When does a collision cost measure?}\label{ip}

Let $K$ be as in Theorem~\ref{planar}. Write $m$ for the number
of digits. Thus $md^s=1$ by strong separation
\cite[\S5.3]{Hutchinson}. For a word $w$ of length $n$ let $a_w$
be the translation of its map. Put $E_t=\pi_t K$.

\subsection{Differences and point coincidences}
The kernel of $p_\theta$ is perpendicular to the unit vector of
angle $\theta$. Consequently $\Iset(K)$ is the image of
$D\setminus\{0\}$ under rotation of the radial direction by a right
angle, followed by reduction modulo $\pi$. It is compact. Indeed, after
the common prefix of two different addresses is removed their difference
is a positive multiple of a vector in
\begin{equation}\label{outer}
 \bigcup_{i\ne j} (a_i-a_j+dD).
\end{equation}
This finite union is contained in $D$ and avoids zero by strong
separation of $K$. In particular the radial map is Lipschitz there.
If the projection is injective then its level-one compact pieces are
disjoint. The projected system is strongly separated, hence
$0<\HH^s(E_t)<\infty$.

Two coincident points need not give two identical cylinder maps. We
next give a proof of the almost-everywhere conclusion that makes this
distinction precise. It also supplies the endpoint argument of
Section~\ref{four}.

\subsection{An open-cover argument}
For a compact $E\subset\R$ and $s>0$ put
\[
 q_s(E)=\inf\left\{\sum_{j=1}^N |U_j|^s:
         U_j\ \text{bounded open intervals},\ E\subset\bigcup_j U_j\right\}.
\]
We use diameter normalization for Hausdorff measure. Suppose
$E$ is covered by $m$ translates of $dE$ and $md^s=1$. Repeating any
such interval cover on all $m^k$ copies at depth $k$ preserves its
total cost and lets the largest diameter tend to zero. Thus
$\HH^s(E)\le q_s(E)$. Also $|E|\le q_1(E)$ without any assumption on $E$.

\begin{lem}[A gap from a finite cover]\label{gap}
If $q=q_s(E)>0$, there is a constant $c>0$ depending only on $E,s$
such that every cover
\[
 E\subset\bigcup_{i=1}^N (b_i+\rho E),\qquad \rho>0,\quad N\rho^s=1,
\]
satisfies $|b_i-b_j|\ge c\rho$ for all $i\ne j$.
\end{lem}
\begin{proof}
Fix a finite open cover of cost $Q<2q$. Its union contains the open
$c$-neighbourhood of $E$ for some $c>0$. If $|b_i-b_j|<c\rho$, the
same cover scaled by $\rho$ and translated by $b_j$ covers both
copies. Cover each of the other $N-2$ copies at cost at most
$\rho^s(q+\eps)$. We obtain
\[
 q\le \rho^s\big[Q+(N-2)(q+\eps)\big].
\]
First fix the proposed cover by $N$ copies, then let $\eps$ decrease
to zero. This gives $2q\le Q$, a contradiction.
\end{proof}

\subsection{Holes at all sufficiently fine scales}
For $c>0$ define the closed class
\[
 G_c=\bigcap_{n\ge1}\ \bigcap_{\substack{|u|=|v|=n\\u\ne v}}
 \left\{t:\ |\pi_t(a_u-a_v)|\ge c d^n\right\}.
\]
These classes are defined by the translations alone. We identify
$\Iset(K)$ with its slope chart whenever the parameter is $t$.

\begin{lem}[Density obstruction]\label{holes}
For every $c>0$ one has $|\Iset(K)\cap G_c|=0$.
Consequently, for almost every $\theta$,
\begin{equation}\label{ae-iff}
 \HH^s(p_\theta K)=0\quad\Longleftrightarrow\quad\theta\in\Iset(K).
\end{equation}
\end{lem}
\begin{proof}
Suppose $\pi_t(z)=\pi_t(z')$ with $z,z'\in K$ distinct. Their
second coordinates differ by $b\ne0$. For the length-$n$ prefixes
$u_n,v_n$ write
\[
 z-z'=a_{u_n}-a_{v_n}+d^n(w_n-w_n'),\qquad w_n,w_n'\in K .
\]
The second coordinate $b_n$ of $a_{u_n}-a_{v_n}$ tends to $b$.
Thus the affine function $v\mapsto\pi_v(a_{u_n}-a_{v_n})$
has a zero $t_n$ for every sufficiently large $n$, with
\[
 |t_n-t|\le\frac{\diam(\pi_t K)}{|b_n|}d^n.
\]
The prefixes are then distinct. As $|b_n|$ is also bounded above,
an interval about $t_n$ of radius $\eta d^n$ misses $G_c$ for some
$\eta>0$ independent of $n$. These holes occupy a fixed fraction
of arbitrarily small intervals about $t$, excluding density one.
The Lebesgue density theorem proves the first assertion.
By Lemma~\ref{gap}, positive $\HH^s(E_t)$ implies
$t\in\bigcup_{j\ge1}G_{1/j}$. Combine this with the injective case.
\end{proof}

For sums of two affine Cantor sets, the intersection-parameter theorem
of Ero\u{g}lu \cite[Theorem 2.14]{Eroglu} gives the same
almost-everywhere conclusion on the noninjective set. In
Lemma~\ref{holes}, the countable union over $j$ is essential. A
positive critical measure need not give one common gap constant for
all the positive directions.

\section{The four-corner threshold and the order of quantifiers}\label{four}

Set $F=K_d-K_d$. Its coding is
\[
 F=(1-d)\left\{\sum_{j\ge0} e_jd^j:e_j\in\{-1,0,1\}\right\}.
\]
Every difference digit is realized by a pair of binary digits.
The three first-level convex hulls have gaps $1-3d>0$, and
$D=C_d-C_d=F^2$ has dimension $\log9/\log(1/d)$.
By symmetry of $F$ the finite collision slopes are exactly
\begin{equation}\label{slopes}
 I_d=\{t:\exists\, x\in F\setminus\{0\},\ tx\in F\}=F/F .
\end{equation}
The vertical direction causes no issue for length. When $d<1/9$ the
Lipschitz bound on \eqref{outer} gives $|I_d|=0$. Equivalently,
restrict to $|x|\ge1/R$ and $|t|\le R$ in \eqref{slopes}. The $9^n$
pairs of prefixes give intervals of length $O_R(d^n)$, whose total
length tends to zero.

\subsection{The critical ratio}\label{nine}
At $d=1/9$ the nine-piece difference dust is a noncollinear
self-similar one-set satisfying the open set condition. Its
invisibility follows immediately from Simon and Solomyak
\cite[Theorem 1.1]{Vis}. We give a second proof using the same gaps
$G_c$ as for the original dust. This argument is useful because it
reduces the change from linear to radial projections to one identity.

\begin{lem}\label{tangent}
If $d=1/9$, then $|F-tF|=0$ for almost every $t\in I_d$.
\end{lem}
\begin{proof}
Suppose $|F-tF|>0$. Then $q_1(F-tF)>0$. At every depth $n$ the
linear image $F-tF$ has a cover by $9^n$ translates of
$d^n(F-tF)$. These translations include \emph{all} the $4^n$
translations of $K_d+tK_d$, with distinct words mapped to distinct
words. Indeed, for a binary pair $(a,b)$ choose the difference
digits $(a,-b)$ in the expression $a-t(-b)$. Now
$9^nd^n=1$ and Lemma~\ref{gap} applies with $s=1$. Hence
$t\in G_c$ for some $c>0$. Lemma~\ref{holes} proves the assertion.
\end{proof}

\begin{prop}[From the tangent to the slope]\label{ribbon}
At $d=1/9$ the set $I_d$ has zero length.
\end{prop}
\begin{proof}
Fix $R\ge1$ and consider the portion $I_R'$ of \eqref{slopes}
represented by $|x|\ge1/R$, $|t|\le R$. In a depth-$n$ pair of
prefixes, put $\rho=d^n$ and write
\[
 x=X+\rho u,\qquad y=Y+\rho v,\qquad u,v\in F,\qquad y=sx.
\]
Here $s$ is a running slope and $X,Y$ are fixed by the prefixes.
Two slopes $s,t$ in this patch satisfying the bounds differ by at
most $C_R\rho$ with $C_R=2R(1+R)$. Indeed, subtract the two equations
and use $|x|\ge1/R$ and $\diam F=2$.
For $\eps>0$ let
\[
 T_n=\{t\in I_R':\ |(F-tF)_{(C_R+1)\rho}|\le\eps\},
 \qquad A_\delta=\{z:\dist(z,A)<\delta\}.
\]
These sets increase with $n$. By compactness of $F-tF$ and
Lemma~\ref{tangent} their union misses only a null subset of $I_R'$.

In each patch meeting $T_n$ choose \emph{one} such $t$.
For every represented slope $s$ in that patch the exact identity
\begin{equation}\label{linchart}
 \frac{sX-Y}{\rho}=v-su=(v-tu)+(t-s)u
\end{equation}
puts the left side in the indicated neighbourhood of $F-tF$.
Here $|u|\le1$. For $R\rho<1/2$ we have $|X|\ge1/(2R)$.
The inverse affine map in \eqref{linchart} therefore bounds the
length contributed by the patch by $2R\rho\eps$. Summing over the
$9^n$ pairs costs at most $2R\eps$. Let $n\to\infty$, then
$\eps\downarrow0$, and finally take the union over integral $R$.
\end{proof}

\subsection{Why the uniform ternary law is needed}
Suppose $d>1/9$. Take the law $\nu$ of independent uniform digits
in $F$. Strong separation gives
\[
 \cH([X]_t)=n\log3+O_d(1),\qquad
 n=\floor{t/\log(1/d)},\quad X\sim\nu.
\]
Indeed a level-$n$ cylinder has diameter $2d^n$, the gaps between
distinct ones are at least $(1-3d)d^{n-1}$, and
$d^{n+1}<e^{-t}\le d^n$. Either of the two partitions meets only
boundedly many atoms of the other. Thus
\[
 2s(\nu)=\frac{\log9}{\log(1/d)}>1.
\]
Corollary~\ref{examples} at the origin gives an absolutely continuous
direction law for $\nu\otimes\nu$. The coordinate axes have zero
mass. Taking the ratio of the second coordinate to the first now
gives an absolutely continuous probability supported on $I_d$.
In particular $|I_d|>0$. Every open interval meeting $I_d$ has
positive mass, since the quotient is continuous at each witness with
nonzero denominator and $\nu\otimes\nu$ has full support on $F^2$.
The same argument in a rotated chart applies at the vertical direction.

There is a trap here. Subtracting two independent fair binary series
gives weights $(1/4,1/2,1/4)$, so the total dimension of two such
differences is $\log8/\log(1/d)$. The strict threshold for that law
would miss the entire range $1/9<d\le1/8$. For a statement about
the set of slopes we are free to choose the measure on its source.

\subsection{The two ends of the positive band}
Every nonzero $x\in F$ has $|x|\in d^n[1-2d,1]$ for some $n\ge0$,
by its first nonzero digit. Hence no collision is possible in
\begin{equation}\label{band}
                  \frac{d}{1-2d}<|t|<1-2d .
\end{equation}
Indeed the absolute values of the nonzero ratios in \eqref{slopes}
belong to $\bigcup_{j\in\Z}d^j[1-2d,(1-2d)^{-1}]$.
The interval in \eqref{band} is nonempty for $d<1/4$, since
$(1-2d)^2-d=(1-d)(1-4d)$. In particular $t=1/2$ always lies in
the band for $d<1/4$. This also clarifies the quantifier in
\cite[p.~10]{Mattila}. The assertion there of almost-everywhere
vanishing for $1/6<d<1/4$ cannot hold over the entire direction
space. The formulation on p.~39, failure of almost-everywhere
positivity, is consistent with \eqref{band} and Lemma~\ref{holes}.

At the other endpoint $d=1/4$ every projection has a collision.
More generally a strongly separated system of $m$ similarities on the
line of common ratio $d$ cannot have $md=1$. If the attractor is $E$,
the images of $E_\eps$ for sufficiently small $\eps$ are disjoint
and have union $E_{d\eps}$. This would give $|E_{d\eps}|=|E_\eps|$,
although at least $2(1-d)\eps$ is lost at the two extreme endpoints.
An injective projection would give just such a system.
Lemma~\ref{holes} now proves Theorem~\ref{corners} in all cases.

\begin{ex}[A harmless collision]\label{touch}
At $t=(1-2d)/d$ the first-level hulls of $K_d+tK_d$ have
length $d(1+t)=1-d$ and left endpoints $(1-d)\{0,1,t,1+t\}$.
Since $t\ge2$, their interiors are disjoint, but two of them meet
at an endpoint belonging to both pieces. The projected critical
measure is positive by the open set condition. At $d=1/4$ and $t=2$
the image is $[0,3]$.
\end{ex}

\begin{proof}[Proof of Proposition~\ref{swap}]
At $t=0,1$ two first-level maps coincide. Otherwise put
$b=\min(t,1-t)>0$ and $M=1+t$. In increasing order the four
translations are $(1-d)\{0,t,1,1+t\}$, with smallest gap $(1-d)b$.
The first contact of the hulls occurs at
\[
 h=\frac{b}{M+b}=\min\left\{\frac{t}{1+2t},\frac{1-t}{2}\right\}.
\]
For $d\le h$ the open interval $(0,M)$ witnesses the open set
condition. More directly, the level-$n$ left endpoints are separated
by $Md^n$ even at equality. An interval of length $d^n/2$ meets at
most two hulls, so the uniform projected law has the required
$s_d$-Frostman bound.

If $r>h$, choose $N$ large enough that $M\sum_{j=1}^N r^j>b$.
At $h$ the finite sum is strictly below $b$. By continuity there is
$d_N\in(h,r)$ with
\[
                   b=M\sum_{j=1}^N d_N^j .
\]
Choose adjacent first digits at gap $b$ before multiplication by
$1-d_N$. Continue the lower digit by $N$ maximal digits and the
upper one by $N$ minimal digits. The equal translations give identical
maps. Removing one word from that level strictly lowers the similarity
dimension of a system for the same image, so its critical measure
vanishes. Solving $r\le h$ proves the claimed interval.
The roots approach $h$ from above, by strict increase of the finite
sums and convergence of the geometric series.
\end{proof}

\section{A criterion allowing overlaps in the difference set}\label{general}

We prove Theorem~\ref{planar}. Throughout, $D=K-K$ is itself
homogeneous, with translations $a_i-a_j$. Distinct pairs may give
the same translation. Even after repetitions are removed the
resulting cylinders may overlap.

\subsection{Dimension and the subcritical case}
A finite union of Lipschitz images as in \eqref{outer} gives the
upper bound in \eqref{idir} and gives $|\Iset(K)|=0$ for $T<1$.
For the reverse dimension bound, take a small cylinder of $D$ away
from zero, inside an open half-plane on which the angle has a smooth
branch $g$. It is a noncollinear self-similar set of dimension $T$.
Use a smooth cutoff outside a neighbourhood of the cylinder to
extend $g$ to the plane. On the cylinder $\nabla g$ has length $1/|z|$ and
its direction varies at nonzero speed in the angular direction.
Indeed $\arg\nabla g=\arg z+\pi/2$ locally. These are the two
nonvanishing conditions of \cite[Theorem 2.7]{Barany}. Its angular
image has dimension $\min(1,T)$. The cylinder may also be taken
inside the preimage of any prescribed open arc meeting the collision
set, after the right-angle change of coordinates. This proves
\eqref{idir} even locally in such arcs.

\subsection{The equality case without separation}
We give the details because at $T=1$ one cannot in general charge
one unit of cost to each distinct difference word.
We use two standard facts about rectifiability, the existence of
approximate tangents on rectifiable one-sets and the
Besicovitch--Federer projection theorem \cite[Theorems 10.6 and 10.8]{Lang}.

\begin{lem}[Critical invisibility]\label{invisible}
Let $D\subset\R^2$ be a noncollinear homogeneous self-similar set of
Hausdorff dimension one. For every $c\in\R^2$, its radial image
from $c$, omitting $c$ itself, has length zero.
\end{lem}
\begin{proof}
By Farkas and Fraser \cite[Corollary 2.3]{FF},
$\HH^1(D)=\HH^1_\infty(D)<\infty$, where the right side is Hausdorff
content. If this measure vanishes, use Lipschitz maps on annuli
about $c$. Otherwise put $\rho=\HH^1|_D$. For Borel $A\subset D$,
subadditivity of content on $A$ and $D\setminus A$, followed by
comparison with measure, gives equality throughout. In particular
\begin{equation}\label{upper}
 \rho(B(x,r))\le 2r .
\end{equation}

First $D$ is purely one-unrectifiable. Choose three noncollinear
points in $D$ and $\delta>0$ so that every line misses at least one
of them by more than $2\delta$. Such a choice follows from the
positive minimum width of their triangle. Take a cylinder about each
point of diameter less than $\delta$. Their $\rho$-masses have a
positive minimum $b$ by similarity. Thus in every cylinder
$Q=a+rD$ and for every line, a subset of $Q$ of mass at least $br$
is at distance greater than $\delta r$ from the line.
If a rectifiable curve met $D$ in a Borel set $A$ of positive
length, choose a point $x$ of relative $\rho$-density one in $A$
at which $A$ has an approximate tangent. For cylinders containing
$x$ with $r\downarrow0$, the mass of $Q\setminus A$ is $o(r)$ by
differentiation in the ball $B(x,2r\diam D)$ and \eqref{upper}.
The portion of $A$ in that ball outside a fixed sufficiently narrow
double cone about its tangent also has mass $o(r)$. This contradicts
the lower bound $br$.

It follows that almost every linear projection of $D$ has length
zero. We explain why this suffices for one prescribed center. Cover
$D\setminus\{c\}$ by countably many cylinders lying in smooth
half-plane charts for $g(z)=\arg(z-c)$. If the direction image has
positive length, some such cylinder $B$ has $|g(B)|>0$.
Write $\eta=g_*(\rho|_B)$. The Lipschitz property on $B$ gives
$\LL^1|_{g(B)}\ll\eta$. Remove a null carrier of the singular part of
$\eta$, remove the null set of $\theta$ for which
$|p_{\theta+\pi/2}D|>0$, and bound the density of the remaining part
by a sufficiently large constant. We obtain a Borel $J\subset g(B)$
of positive length such that
\[
 \eta|_J\le M\LL^1,\qquad |p_{\theta+\pi/2}D|=0\quad(\theta\in J).
\]
One can remove a Borel null superset of the exceptional directions.

Then $A=B\cap g^{-1}(J)$ has positive $\rho$-mass. Choose a relative
density point $x\in A$ and nested cylinders
$Q_n=b_n+r_nD\subset B$ containing $x$, using an address in $B$.
The same ball estimate gives
\[
 \rho(A\cap Q_n)=r_n\rho(D)-o(r_n).
\]
But $Dg_x$ is a nonzero multiple of $p_{g(x)+\pi/2}$. Taylor expansion
at $x$ puts $g(Q_n)$ inside a translate of the
$O(r_n^2)$-neighbourhood of $r_nDg_x(D)$. The compact set $Dg_x(D)$
has zero length, so $|g(Q_n)|=o(r_n)$. This contradicts
\[
 \rho(A\cap Q_n)\le\eta(J\cap g(Q_n))\le M|g(Q_n)|.
\]
Only one address at a density point has been used. Overlaps between
different cylinders do not enter the estimate.
\end{proof}

\subsection{The supercritical case}
We will use the following consequence of the linear projection and
Fourier decay estimates in \cite{SS}. A proof independent of the
product theorem is given in Appendix~\ref{homog}.

\begin{lem}[Homogeneous direction law]\label{homrad}
Let $\sigma$ be the equal-weight law on a strongly separated
homogeneous planar self-similar set of dimension greater than one.
For every center the radial image of $\sigma$ is absolutely
continuous with respect to angular length.
\end{lem}

Suppose $T>1$ and choose $1<u<T$. For all sufficiently small $r>0$
a maximal $4r$-separated family of points of $D$ has cardinality
$N\gtrsim r^{-u}$, since the corresponding balls cover $D$. Choose
$m$ with $dr<d^m\diam D\le r$. Select a level-$m$ cylinder through
each point. Their mutual distances are at least $2r$ and
$Nd^m>1$ for small $r$. The new maps have a strongly separated
attractor $L\subset D$ of dimension greater than one.

If an open arc meets $\Iset(K)$, take a difference vector witnessing
this and then a whole cylinder of $D$ containing that vector and
avoiding the origin, with directions mapping into the arc. Its
similarity sends $L$ to a strongly separated subset of the same
dimension. Lemma~\ref{homrad} applied there gives positive angular
length in the arc. Together with Lemmas~\ref{invisible}
and~\ref{holes} this proves \eqref{ilen} and \eqref{crit-general},
and completes Theorem~\ref{planar}. At $s=1$ the collar argument in
Section~\ref{four} shows in particular that $T>1$ is forced.

\subsection{Digit products and a direct use of the analytic theorem}

\begin{cor}\label{digit}
Let $A,B$ be non-singleton digit attractors on the line with common
positive ratio $d$ and strong separation. Suppose $K=A\times B$
has dimension $s\le1$. Then almost all projections have positive
$\HH^s$ measure exactly when
\[
                     \dd(A-A)+\dd(B-B)\le1.
\]
If the two difference systems have $m,n$ distinct digits respectively
and satisfy the open set condition after repetitions are removed,
the test becomes $dmn\le1$.
\end{cor}
\begin{proof}
For a homogeneous compact attractor $H$ the Hausdorff and box
dimensions agree. To see the upper box bound, repeat the separated
selection above for $H$ with any $u$ below its upper box dimension,
along a sequence of scales at which $N\ge r^{-u}$. The subsystem
has dimension at least $u-o(1)$. Thus the product
$(A-A)\times(B-B)$ has dimension equal to the sum of the two
dimensions, by product covers and the product of the separated
subsystems. Theorem~\ref{planar} gives the first statement, and the
open set condition gives the two similarity dimensions.

For the supercritical implication in this product case, one can
bypass Lemma~\ref{homrad}. Choose separated subsystems on the two
factors with dimensions adding to more than one. Their uniform laws
have these information dimensions. Apply Corollary~\ref{examples}
at the origin. For a prescribed arc, first put this product inside
a suitable cylinder as above. The translated and rescaled law is
still a product of self-similar laws.
\end{proof}

\section{Independent clocks with revealed labels}\label{clocks}

We now prove the analytic theorem used in the projection argument.
There are two sources of randomness. The measure under observation is
conditioned on its sequence of contractions, while the point at which
we take the differential is first sampled independently. The proofs of
Propositions~\ref{extra} and~\ref{typical} explain why the conditional
linear images have enough entropy. In Section~\ref{fourier} we will
choose which translations to reserve. The last step, in
Section~\ref{bands}, returns to the nonlinear observations on the
original product cylinders.

\subsection{Conditioning on the contractions}
We first work in a model independent of $F$. On each arm $1\le i\le k$ take independent identically distributed letters in a finite alphabet $\A_i$, independently across arms. The letters specify similarities $x\mapsto b_{ia}+\rho_{ia}x$ as above, and each carries a finite label which determines $\rho_{ia}$, including its sign. Let $\Cal$ be the entire array of labels, called the calendar. Given $\Cal$, letters remain independent, with the corresponding conditional laws. Denote the coded vector by $U$ and its law given $\Cal=\omega$ by $\nu_\omega$. No nondegeneracy is required for these laws. All coding takes place in a fixed bounded region.

Write $\ell_{ia}=-\log|\rho_{ia}|$, $\ell_i^+=\max_a\ell_{ia}$ and $\ell_-,\ell_+$ for the common minimum and maximum over all arms. For a word on one arm let $\ell_w,\rho_w,b_w$ be its duration (sum of durations), signed ratio and translation. For a tuple $w$ use $b_w$ for the vector of translations.

\subsection{States and equilibrium}
In $\R^k\times\{\pm1\}^k$ take the closed subgroup generated by the diagonal time translations $(t{\bf1},+)$ and the individual increments $(\ell_{ia},\operatorname{sgn}\rho_{ia})$ acting on their own coordinate only. Identify $(d,\theta)$ with
$C=\diag(\theta_i e^{-d_i})$. Our compact state space $\mathcal S$ is the closure in this group of the states with $0\le d_i<\ell_i^+$. Starting at $C$, at time $t\ge0$ use on each arm the shortest prefix satisfying $d_i+\ell_{w_i}\ge t$, possibly empty. Denote the tuple by $W_t$ and the new state by
\[
                 C_t=e^t C\diag(\rho_{w_i}).
\]
It belongs to $\mathcal S$, and is known from $C$ and $\Cal$. With the unused tails $U'$ one has
\begin{equation}\label{stop}
                    CU=C b_{W_t}+e^{-t} C_t U'.
\end{equation}
The unused arrays are fresh independently of the stopped prefixes (prior to conditioning on their future labels). Parsing successive time intervals gives the same prefixes as stopping once at their total time. In particular $P_t f(C)=\E f(C_t)$ is a Markov semigroup.

\begin{lem}\label{clock}
There is a stationary probability $m$ on $\mathcal S$ such that for continuous $f$
\[
             T^{-1}\int_0^T P_t f(C)\,dt\ \longrightarrow\ \int f\,dm
\]
uniformly in $C$.
\end{lem}
\begin{proof}
Restrict Haar measure of the closed subgroup to $d_i\ge0$ and weight by
$\prod_i q_i(d_i)$ where $q_i(d)=\pr(\ell_{ia}>d)$. Normalize to a probability. The weight has bounded support, positive on a relative open set by diagonal translation. Hyperplanes of any fixed delay are null by the same translations.

Here is a direct invariance check. For each possible tuple of words, change variables from the start state to the end state by translation in the group. At an end delay $u\ge0$, the starting delay on this arm was $u+t-\ell_w\ge0$. For a nonempty word the last duration must exceed $u$. For the empty word there is no such restriction. The sum of
\[
                       p_w q_i(u+t-\ell_w)
\]
over these possibilities equals $q_i(u)$, where $p_w$ is word probability. Indeed read independent letters in reverse word order, taking the longest prefix of duration at most $u+t$. The next duration must exceed the remainder. Including the empty case, the restriction is exactly that the first duration exceed $u$. Multiplication over arms proves invariance, including the signs.

For $T\ge1$ the averages are equicontinuous. Couple close starting states by the same letters. The signs initially agree and the renewals on each arm are shifted by the difference of the initial delays. The set of times up to $T$ with different prefix lengths has length $O((T+1)\max_i|d_i-d_i'|)$ by $\ell_->0$. Elsewhere the states are uniformly close. Every uniform subsequential limit $h$ for $T\to\infty$ is continuous and satisfies $P_t h=h$ for all $t$, by the semigroup identity.

From a maximum of $h$ one can reach a dense set of states, and $h$ remains maximal at every such state. To see density, modulo diagonal translations the semigroup of increments is dense in the generated closed group. Indeed the real duration vectors have a strictly positive combination equal to $\mathbf1$, with coefficients $1/(|\A_i|\ell_{ia})$. Arbitrarily large integer multiples of this list are arbitrarily close to lists of even integers, by recurrence on a torus (or the pigeonhole principle). This gives returns arbitrarily close to the identity modulo diagonal time, with all counts arbitrarily large and common elapsed time arbitrarily large. Thus any signed integer combination can be replaced, to arbitrary accuracy modulo diagonal time, by a positive one with arbitrarily large counts. To approach a state with $0<d_i<\ell_i^+$, choose the corresponding words ending on each arm with a maximal-duration letter. The needed common time is positive and can be made arbitrarily large. The strict delay inequalities guarantee exactly the required stopping rule. Such target states are dense by the definition of $\mathcal S$ and small diagonal translations. Therefore $h$ is constant. Its value is fixed by stationarity. Compactness proves the assertion.
\end{proof}

\subsection{Conditional entropy rates}
For a linear observation $P:E\to\R^a$ put
\[
     A_P(C,t)=\cH([PCU]_t\mid\Cal),\qquad
     \overline A_P(t)=\int A_P(C,t)\,dm(C).
\]
Unless explicitly conditioning on a specific calendar, conditional entropy includes averaging. Constants in grid comparisons are uniform on norm-bounded families of $P$ in fixed dimensions. A bounded error in grid units gives only bounded ambiguity and costs $O(1)$ in entropy, including for translated grids.

\begin{lem}\label{rates}
The function
\[
                   D(P)=\lim_{t\to\infty}\overline A_P(t)/t
\]
exists, is lower semicontinuous and depends only on the kernel. If $D(P)>u$ on a compact family, uniformly there and for $C\in\mathcal S$, $t,b\ge0$,
\begin{equation}\label{low}
              A_P(C,t+b)-A_P(C,t)\ge ub-O(1).
\end{equation}
For each $P$ one has
\begin{equation}\label{high}
              \overline A_P(t+b)-\overline A_P(t)\le b D(P)+O(1).
\end{equation}
\end{lem}
\begin{proof}
Condition additionally on the stopped prefix at $t$ when estimating the fine information beyond the coarse grid. Given that prefix, the coarse grid has bounded ambiguity and the fine observation reads the tail at depth $b$ up to a translation. By \eqref{stop} and the chain rule,
\begin{equation}\label{super}
             A_P(C,t+b)\ge A_P(C,t)+\E A_P(C_t,b)-C_0.
\end{equation}
Here we used the fresh tail calendar after averaging. Possible non-nesting costs a constant. Integrating gives superadditivity after subtraction of $C_0$, hence the limit by dividing into equal blocks and a bounded remainder. Equality for identical kernels follows from the bounded grid ambiguity of a fixed linear isomorphism on the image in either direction.

At each fixed block length $j>0$, average the entropy over a known uniform translation of the grid in one unit cube. This is continuous in $P,C$ by dominated convergence and differs from $A_P(C,j)$ by $O(1)$. Subtract a fixed constant to get a continuous minorant $A'_P(C,j)$ of $A_P(C,j)-C_0$ differing by $O(1)$. Thus $D$ is the supremum of the continuous functions $\overline A'_P(j)/j$ on a bounded family. Iterate \eqref{super} in blocks of length $j$ and average over initial offsets in $[0,j]$. For $b\ge j$ this gives
\[
            A_P(C,b)\ge j^{-1}\int_0^{b-j}P_t A'_P(\cdot,j)(C)\,dt-O(1).
\]
Each $P$ with $D(P)>u$ admits a neighborhood and a $j$ for which $\overline A'_P(j)/j$ is uniformly above $u$. Lemma~\ref{clock} applies uniformly to compact families of continuous functions by a finite net. A finite cover therefore gives $A_P(C,b)\ge ub-O(1)$, and \eqref{super} gives \eqref{low}.

Now take $C$ independent with law $m$ and put
\[
                    J_b=\cI(W_b;PCU\mid C,\Cal).
\]
Additivity in $b$ follows because the cut of a longer prefix is known from $C,\Cal$, and given the shorter prefix the observation is equivalent to that of the fresh tail in the new state. Use stationarity and the chain rule. Thus $J_b=bJ_1$ by nonnegativity. Also
\[
 \overline A_P(t+b)-\overline A_P(t)
             =\cI(W_b;[PCU]_{t+b}\mid C,\Cal)+O(1),
\]
with grid error independent of $t,b$ by \eqref{stop}. For fixed $b$ this information tends to $J_b$ as $t\to\infty$. Finite-valued $W_b$ suffices. Indeed first quantize the vector by fixed nested grids translated to have null boundaries, then recover each such fixed label with error tending to zero. Martingale convergence on these grids gives the claim. Telescope along $t=0,b,2b,\ldots$ and divide by the number of terms to get $b D(P)=J_b+O(1)$. Hence $J_1=D(P)$ by letting $b$ grow, and data processing proves \eqref{high}.
\end{proof}

\subsection{Uniform estimates given a calendar}
Use $\cH_\omega$ for entropy under a particular calendar. The following two consequences will be used at different points.
\begin{lem}\label{az}
Fix a compact family with $D(P)>u>0$. The following bounds hold for every starting state $C$ at depth $b$.
\begin{enumerate}
\item Outside calendars of probability $O(e^{-cb})$,
$\cH_\omega([PCU]_b)\ge ub$ simultaneously for all $P$ in the family.
\item For each fixed $P$ one can remove a submeasure of $\nu_\omega$ of expected mass $O(e^{-cb})$ so that the remainder $\nu_\omega^g$ satisfies
\[
             (PC)_*\nu_\omega^g(B(y,e^{-b}))\le e^{-ub}
                     \qquad\text{for all }y.
\]
\end{enumerate}
The constants are uniform on the family and in $C$.
\end{lem}
\begin{proof}
Fix $u<u'<u''<\inf D(P)$. Use consecutive clock intervals of a large fixed length $j$, fitting $N=\floor{b/j}$ intervals. At current state $C'$ let the block label be $[PC'b_w]_j$ with $w$ the stopped tuple for the next interval. Its entropy given the calendar within that block, averaged over that calendar, is at least $ju''-O(1)$ by \eqref{low} and the bounded tail error in \eqref{stop}. All ambiguity constants below are independent of $j$.

For (1), let $H_i$ be this label entropy for the realized block calendar at step $i$. At fixed $\omega$ the grid entropy is at least $\sum_{i=1}^N(H_i-C_1)-O(1)$ by the conditional version of the chain argument for \eqref{super}, replacing each block reading by its prefix label. Each $H_i$ is bounded for fixed $j$, with conditional expectation given the past at least $ju''-O(1)$. Choosing $j$ sufficiently large, the bounded martingale difference inequality gives the lower bound $u'b$ except with probability $O(e^{-cb})$, for each fixed $P$. Take a finite $e^{-j}$-net in the family. Each block entropy changes by $O(1)$ on passing to the net by bounded grid ambiguity. Choosing $j$ to absorb this cost gives (1).

For (2), let $Y_i$ be minus the logarithm of the probability of the observed block label given the block calendar and incoming state. Again these variables are bounded for fixed $j$, with the same conditional expectation bound. For a prescribed final target ball, with $\omega$ fixed, at every step given the previous actual letters, a hit allows only $e^{C_2}$ next block labels. Subtract the past and rescale the target, using the bounded tail error. Thus the integral of
$\exp(\sum_{i=1}^N(Y_i-C_2))$ on a hit is at most one. Indeed at each node, summing the weighted probabilities over the allowed labels gives at most one, so this follows by induction. Delete codes with $\sum(Y_i-C_2)<ub$. Their probability, now averaging over calendars, is exponentially small by the same martingale estimate. Pushing forward the retained codes proves (2).
\end{proof}

\section{Exchanging independent blocks under strict observations}\label{exchange}
Write $\pi_V$ for orthogonal projection with kernel $V$, retaining ambient coordinates when convenient. A surjection $P:E\to\R^a$ is called strict if
\[
                D(\pi_L P)>D(P)-1
\]
for every line $L\le\R^a$. The non-strict inequality always holds by counting lifts in a bounded region. We can use orthonormal image coordinates, or more generally postcompose with any fixed isomorphism, without changing strictness, since the lines being erased just correspond under that isomorphism.

Let $C$ have law $m$, independent of all codes. For a positive integer $n$ write
\[
                    Z_n=e^n C b_{W_n}.
\]
Thus $Z_n$ differs from $e^n CU$ by a bounded vector. For a linear map $P$ into $\R^a$ and $B>0$ put
\[
        J_n(P,B)=\cH\big(\floor{e^{Bn}P Z_n+\xi}\mid C,\Cal,\xi\big)
\]
with independent uniform shift $\xi\in[0,1)^a$. This is continuous in $P$ for fixed $n,B$ by dominated convergence. Comparisons for maps with the same kernel cost $O(1)$, even on expanding regions, by comparison at the scale of a single cell.

\begin{prop}[Extra precision]\label{extra}
For every strict surjection $P$ and each fixed $B>0$,
\[
                         J_n(P,B)=n D(P)+o(n).
\]
\end{prop}

\subsection{A displacement test}
Rank zero is immediate, so assume $a>0$. Write $D=D(P)$. By Lemma~\ref{rates} and compactness choose $\rho>0$ such that
$D(\pi_LP)>D-1+2\rho$ for all $L$. For each $\eta>0$ and all sufficiently large integers $M$, at every $t\ge\log M$ the following holds for all but $\eta$ of the pairs $(C,\omega)$. For $Y=e^t PCU$ under this fixed calendar and starting state,
\begin{equation}\label{deficit}
             \cH_\omega([Y]\mid[Y/M],[\pi_LY])
                    \le (1-\rho/2)\log M\qquad\text{for every }L.
\end{equation}
Here and below any statement giving a simultaneous bound can use the measurable good event from the finite-net proof of Lemma~\ref{az}.

To see this, condition further on the prefix at $t-\log M$. The coarse grid has bounded entropy given this prefix, and the finer projected grid reads a translated fresh tail at depth $\log M$. Its starting state depends only on the calendar read so far. Thus outside $O(M^{-c})$ of the pairs, by Lemma~\ref{az}(1),
\[
          \cH_\omega([\pi_LY]\mid[Y/M])
               \ge (D-1+\rho)\log M-O(1)
\]
simultaneously. A nonpositive lower coefficient needs no lemma. Likewise for an arbitrarily small fixed $\gamma>0$ we have
$\cH_\omega([Y]\mid[Y/M])\ge(D-\gamma)\log M-O(1)$ except with polynomially small failure probability. Its mean is at most $D\log M+O(1)$ by \eqref{high}, since $M$ is integral. Subtract the lower bound and use Markov's inequality on the good pairs. Taking $\gamma$ small enough, outside mass at most $\eta$ (including all earlier failures) this entropy is at most $(D+\rho/4)\log M$. The grid $[Y]$ specifies $[\pi_LY]$ to bounded ambiguity, proving \eqref{deficit}.

Fix constants $0<c_1<c_2$. For such a good pair $(C,\omega)$ there is no coupling of two copies of $Y$ with
\begin{equation}\label{shift}
        \pr\{|Y_1-Y_0-z|>\delta\}\le\delta,\qquad
                   c_1\le |z|\le c_2,\qquad \delta=M^{-2},
\end{equation}
once $M$ is sufficiently large. Otherwise iterate the coupling as a stationary Markov chain for $M$ terms. With probability at least $1-M\delta$, the path is within $M\delta$ of the progression starting at its first point with step $z$. On such a path, $([Y_i/M],[\pi_{\R z}Y_i])$ takes boundedly many values and each label $[Y_i]$ occurs boundedly many times, independently of $M$. At a uniform independent index the entropy on the left in \eqref{deficit}, even after conditioning also on the path, is therefore at least $(1-M\delta)(\log M-O(1))$ on average. This contradicts \eqref{deficit}.

\subsection{Detecting a swap}
Fix $K>0$. Use an independent random shift $s=(i/q)\mathbf1$, where $i$ is uniform on $0,\ldots,q-1$ and $q$ is a large fixed integer. Put
\[
         I_t=\cI(W_K;\floor{e^{K+t} PCU+s}\mid C,\Cal,s).
\]
Conditioning on the prefix reads the tail with translated grid. By \eqref{stop} and stationarity,
\[
               I_t=\overline A_P(K+t)-\overline A_P(t)+O(1).
\]
Consequently for $T\le t_1\le t_2\le3T$,
\begin{equation}\label{growth}
                 I_{t_2}-I_{t_1}\le o(T)\qquad(T\to\infty)
\end{equation}
uniformly in $K$, using \eqref{low} with $u$ arbitrarily close to $D$ and \eqref{high}.

At fixed $C,\Cal$ couple two stopped prefixes $w,w'$ of the appropriate conditional law, independently of the shift. Call it a jump when
\[
               c_1\le e^{K+t}|PC(b_w-b_{w'})|\le c_2 .
\]
The suffix state after either prefix is the same, a crucial benefit of revealing the calendar. Put $b=\log(q^2+1)$. For $q$ sufficiently large in terms of $M$, and $t\ge\max(\log M,b)$, we claim
\begin{equation}\label{jump}
             \pr(\text{jump})\le \eta+C_M (I_{t+b}-I_{t-b}).
\end{equation}
The probability includes averaging over starting states and calendars. Indeed reveal the pair, then use a fair bit to select one endpoint, with fresh letters conditioned on the remaining calendar as suffix. When a jump occurs and the suffix state and calendar satisfy \eqref{deficit} at depth $t$, the fine observation laws given the two choices have total variation distance at least $\delta$, for every shift. Otherwise couple the fine labels maximally and then the two suffixes conditionally on the labels. Agreement would force a displacement as in \eqref{shift}, with error at most $\sqrt a\,e^{-b}<\delta$. Thus the fine information about the bit is at least a fixed positive multiple of $\delta^2$, by Pinsker's inequality. At coarse resolution, using identical suffixes gives agreement except on at most $a$ shifts for each suffix. The scaled distance is less than $1/q$. Revealing the suffix, the mean coarse information about the bit is at most $a\log(2)/q$.

For the other pairs the increment of bit information is nonnegative by nesting, since $e^b=q^2+1$ preserves the shifted grid boundaries. By the chain rule the mean bit increment is at most the prefix increment, as the observation depends on the pair and bit only via the selected prefix. Finally, the suffix pair of state and calendar has the original product law by stationarity. This proves \eqref{jump}.

Take consecutive adjoining windows of radius $b$ in $[T,3T]$. By telescoping and \eqref{growth}, for all sufficiently large $T$ there is a $t$ in this interval for which every such coupling has jump probability at most $2\eta$. The threshold for $T$ is independent of $K$.

\subsection{Exchanges and successive bits}
For fixed state and calendar draw edges on the possible $n$-time prefixes of equal conditional probability when
\begin{equation}\label{ann}
         c_1 2^{-j}\le |P e^n C (b_w-b_{w'})|\le c_2 2^{-j}.
\end{equation}
Choose a maximal matching by any fixed ordering. Its endpoints cover the edges. Averaged over $C,\Cal$, their conditional probability tends to zero as $j\to\infty$, uniformly in $n$.

Indeed take $K=n+j\log 2$, $T=j(\log 2)/4$ and choose $t$ as above. Parse the $K$-time prefix into durations $t,n,K-t-n$. Exchange the middle word with its matched partner, if any, using the state and remaining calendar at time $t$. This is an involution preserving conditional probabilities. The parsing, states and remaining calendar are unaffected, and the middle probabilities agree. The exchanged pair is a jump, since its projected difference scaled by $e^{K+t}$ is exactly $2^j$ times the difference in \eqref{ann} at the middle state. This state and the remaining calendar have the original joint law. Thus the mass of the cover is bounded by $2\eta$, proving the assertion as $\eta$ was arbitrary.

\begin{proof}[Proof of Proposition~\ref{extra}]
Start with a unit grid on $P Z_n$ with known independent uniform origin and refine it dyadically, keeping this origin. The initial entropy conditioned on $C,\Cal$ and the origin is $nD+o(n)$ by \eqref{stop}. Reveal also the conditional word probability. This costs $O(\log(n+1))$ by counting letter multiplicities, since the total number of consumed letters is $O(n+1)$ and every conditional one-letter probability comes from a finite list.

At mesh $2^{-j}$ fix a small $\zeta>0$ and use the cover for $c_1=\zeta$, $c_2>\sqrt a$. In each occupied parent cell with a specified word probability, choose the first possible word outside the cover, if any. Predict the child by this representative. If the actual word is outside the cover then its observed location differs from the representative by less than $\zeta 2^{-j}$. A mistake requires proximity of the actual point to a child boundary, of probability $O_a(\zeta)$ over the random origin. Including the cover, the mean error is $O_a(\zeta)+o_{j\to\infty}(1)$ uniformly in $n$. Fano's inequality on $2^a$ children and the chain rule show that $O_B(n)$ refinements cost $o(n)$, by first letting $n$ grow then $\zeta\downarrow0$. Grids of comparable mesh, with any known shifts, differ by bounded entropy. This proves the proposition.
\end{proof}

\section{Full entropy for typical differentials}\label{analytic}
Return to the original product $\mu$ and open set $\Om$ of Section~\ref{intro}. These now supply observation parameters for a possibly \emph{different} revealed-label model as in Section~\ref{clocks}. There is no coupling between the two in this section.

\begin{lem}\label{sublevel}
For compact $K\subset\Om$ and any fixed finite-dimensional normed space of real analytic functions on $\Om$, there are $C_*,\alpha>0$ such that
\[
          \mu\{x\in K:|f(x)|\le u\}\le C_* u^\alpha
              \qquad(0<u<1,\ \|f\|=1).
\]
\end{lem}
\begin{proof}
Every nonzero polynomial has a nonzero value on $X$. Each factor of the product support is infinite, so use the univariate assertion successively. Indeed a finite invariant support would be mapped onto itself by each similarity, impossible for positive diameter. By compactness and analyticity, for some $M\ge1$ every unit function has at each point near $K$ some derivative of order at most $M$, including order zero, bounded away from zero uniformly. Otherwise a limiting function has a zero of infinite order, contradicting connectedness. Derivatives through order $M+1$ are uniformly bounded on a compact neighborhood.

Stop the original codes at a common time $t$ from the identity, using the rule in Section~\ref{clocks}. A product cylinder meeting $K$ has map $y\mapsto z+e^{-t} C' y$ with $C'$ uniformly bounded and uniformly invertible. For large $t$, expand $f(z+e^{-t} C'y)$ as a polynomial in $y$ about a fixed point in $X$, through degree $M$. Its coefficient norm is at least $c e^{-Mt}$ and its error on $X$ is $O(e^{-(M+1)t})$. Every polynomial of norm one and degree at most $M$ has absolute value bounded below by a fixed positive number on some product subcylinder of fixed letter length, by the first observation, continuity and a finite cover. Hence a fixed positive fraction of addresses in the original cylinder have $|f|\ge c' e^{-Mt}$. The excluded fraction can be a union of children stopped at $t+J$ for a fixed large $J$, since that stop reads at least the prescribed number of additional letters on every arm. Iterating only on cylinders meeting $K$ while $c'e^{-Mt}>u$ proves the claim.
\end{proof}

\begin{prop}\label{typical}
If \eqref{rank} holds and the revealed-label model satisfies $D(\id_E)>r$, then
\[
                        D(dF_x)=r
                 \qquad\text{for }\mu\text{-almost every }x\in\Om.
\]
\end{prop}
\begin{proof}
The differential has rank $r$ almost everywhere by Lemma~\ref{sublevel}. Suppose the conclusion fails on a set of positive mass in a compact $K\subset\Om$ of full-rank points. At each such failure successively erase lines in the image along which the rate falls by exactly one, stopping when the residual observation is strict. If $l$ lines were erased, then $0\le l<r$, and the remaining kernel $V$ satisfies
\begin{equation}\label{focus}
         \dim V=k-r+l,\qquad \rk(dF_x|_V)\le l,\qquad
                    \lim_{n\to\infty} J_n(\pi_V,B)/n<r-l
\end{equation}
for any fixed $B>0$, by Proposition~\ref{extra}. Here the last rate is $D(dF_x)-l$.

We choose the constants for a common-subspace argument. Take $\beta$ so large that the number of all possible ordered pairs of $n$-time words over all starting states and calendars is at most $e^{(\beta-1)n}$ for large $n$. This is possible since $\ell_->0$. Take
\[
       a_d=A-2d\quad(0\le d\le k),\qquad
  a_k>1,\quad \alpha a_k>\beta k+1,\qquad B>A+1,
\]
where $\alpha$ is from Lemma~\ref{sublevel} for the span of differential minors of all orders, including the constant function. By taking countably many choices of $l$, rational $s<r-l$ and integer $N$, we may impose the first two conditions of \eqref{focus} and
\begin{equation}\label{small}
                    J_n(\pi_V,B)\le sn\qquad(n\ge N)
\end{equation}
on an incidence set projecting onto a positive-mass subset of $K$. This incidence set is compact by continuity. Use normalized restriction of $\mu$ to its projection and choose a Borel $V$ over each point, for example by successively selecting the first closed ball of radius $2^{-j}$ from finite covers of the Grassmannian meeting the previously retained compact fiber, and intersecting with that ball. Denote the joint law by $\lambda$.

For each large $n$ maximize $d$ such that some $d$-plane $U_n$ satisfies
\begin{equation}\label{tube}
          \lambda\{\|\pi_V|_{U_n}\|\le e^{-a_d n}\}\ge e^{-\beta d n}.
\end{equation}
The zero subspace qualifies. Necessarily $d\le l$. Otherwise on this event all $(l+1)$-minors of $dF_x$ restricted to an orthonormal frame of $U_n$ are $O(e^{-a_d n})$. At least one such minor, as an analytic function, has norm bounded below uniformly by \eqref{rank} and compactness of frames. Lemma~\ref{sublevel} contradicts \eqref{tube} for large $n$.

Condition $\lambda$ on the event in \eqref{tube}. Fix a starting state $C$. If $y=e^n C(b_w-b_{w'})$ for two candidate words with
\[
                 |\pi_{U_n} y|\ge1,\qquad
                 |\pi_V y|\le\sqrt{k}\,e^{-Bn},
\]
then $\|\pi_V|_{U_n+\R y}\|\le e^{-a_{d+1}n}$. Indeed the new orthogonal direction is obtained by subtracting the component on $U_n$, of length $O(e^n)$, and normalizing by a length at least one. Maximality of $d$ bounds the conditional probability for any such pair by $e^{-\beta n}$. By a union bound, outside conditional mass $e^{-n}$, agreement of the fine projected labels in \eqref{small} forces agreement to within one unit after applying $\pi_{U_n}$ to the unprojected vectors, for all pairs simultaneously. This assertion is uniform over the grid shift. The exceptional set may depend on $C$.

Average first over the independent state, calendars and shifts, then over the conditioned incidence law. Reading the natural grid on $\pi_{U_n} Z_n$ from the fine label costs $O(1)$ entropy, including $O(n e^{-n})$ for the bad pairs of state and parameter. Indeed the natural grid has at most $e^{O(n)}$ possibilities, and for fixed good state and parameter each fine cell has only boundedly many possible natural labels. The incidence parameter is independent of the coded vector and its calendar. Using \eqref{small} and restoring $d$ coordinates in a ball of radius $O(e^n)$ gives
\[
       \overline A_{\id_E}(n)
           \le \cH([\pi_{U_n} Z_n]\mid C,\Cal)+dn+O(1)
           \le (s+l)n+O(1).
\]
Since $s+l<r$, this contradicts the hypothesis.
\end{proof}

\section{Independent spare translations}\label{fourier}
We now construct the revealed-label model from the original product, using blocks of length $h\ge2$ as letters on each arm. In every original system two letters $a,b$ have different fixed points. Otherwise the attractor would be a singleton. Thus $ab$ and $ba$ have the same signed contraction and distinct translations, of difference $\Delta_i=b_{ba}-b_{ab}\ne0$.

The label of an $h$-block specifies its signed contraction and whether it begins with $ab$ or $ba$ in the sense of membership in the pair $\{ab,ba\}$, without distinguishing the two. Call such a block active. On active blocks make the pair canonical, always $ab$, and reserve an independent fair bit recording the exchange. Indeed the two probabilities agree, even after the rest of the block is given. In the revealed-label model keep the original block alphabet with its probabilities, but use the canonical translation on active blocks. Then the original law disintegrates as
\begin{equation}\label{split}
              \mu=\E_\omega(\nu_\omega*\sigma_\omega),
\end{equation}
where $\nu_\omega$ is the conditional law of this model and $\sigma_\omega$ is a product of independent sparse translation laws. On arm $i$ the latter is the law of
\begin{equation}\label{coins}
                 \sum_{j\ {\rm active}}\Delta_i
                          \left(\prod_{\lambda<j}\rho_{i,\lambda}\right)\xi_{i,j},
\end{equation}
where $\rho_{i,\lambda}$ are the signed block contractions known from $\omega$, and $\xi_{i,j}$ are independent fair bits. The sum is independent of the canonical part given $\omega$.

There are only $(h+1)^{O(1)}$ labels on each arm, by multiplicity counting. Consequently for the new model
\begin{equation}\label{preserve}
                 D(\id_E)\ge \sum_i s(\mu_i)-O(\log(h+1)/h).
\end{equation}
Indeed at time $t$ use the first $N=O(1+t/h)$ blocks on each arm, enough to leave bounded error in grid units at that depth, the implicit constant independent of $h$. With $C$ fixed, the original grid entropy of the scaled vector is $\sum_i\cH([X_i]_t)+O_h(1)$ since all states are uniformly invertible at fixed $h$. Revealing the first $N$ labels and reserved bits costs $O(N\log(h+1))$. For the truncated readings later labels give no information. Given those data we only translate the canonical sum, whose conditional grid entropy differs from $A_{\id_E}(C,t)$ by $O(1)$ after averaging. This proves \eqref{preserve}. Fix $h$ sufficiently large that $D(\id_E)>r$.

\subsection{Small exceptional sets of frequencies}
Use $\widehat\sigma(\xi)=\int e^{-2\pi i \xi\cdot y}\,d\sigma(y)$. Write $\sigma_{i,\omega}$ for an arm marginal. We give the short counting argument for the random sparse factors.

\begin{lem}\label{ek}
Given $\gamma>0$ and $A_0<\infty$, there are $\delta,c>0$ such that for large $R$ outside calendars of probability $O(R^{-c})$, on each arm
\[
     \{\xi\in[-A_0R,A_0R]:|\widehat\sigma_{i,\omega}(\xi)|>R^{-\delta}\}
\]
is covered by at most $R^\gamma$ unit intervals.
\end{lem}
\begin{proof}
Work on one arm. Use the first $L=m_0\lceil (\log R)/(m_0\ell_-)\rceil$ blocks, where the durations are those of the new model and $m_0$ is a large fixed integer. Split these into consecutive groups of length $m_0$. At each group containing an active index, choose the first, denoted $j$. By independence and positive probability of activity, for any small $\kappa>0$ one can choose $m_0$ so that outside $O(R^{-c})$ probability the fraction of empty groups is below $\kappa$. This follows from the exponential binomial bound.

For a tested frequency the magnitude of the Fourier transform is bounded by the product over representatives of
\[
                  |\cos(\pi v_j)|,\qquad
         v_j=\xi\Delta_i\prod_{\lambda<j}\rho_{i,\lambda}.
\]
Choose $u>0$ so that $2u(1+e^{2m_0\ell_+})<1$. For sufficiently small $\delta>0$ a product above $R^{-\delta}$ allows at most a further fraction $\kappa$ of groups with $\operatorname{dist}(v_j,\Z)>u$. Declare them and the empty groups bad.

Given their locations, encode nearest integers to the phases in reverse order, also using the two endpoints $j=L+1,1$ (with the same phase formula). At $L+1$ there are $O(1)$ possibilities. Between consecutive good groups with no intervening gap the earlier nearest integer is unique given the later one. To recover it, divide back by the known signed contractions and use the choice of $u$. Across a run of $b\ge1$ bad groups there are at most $O(\exp((b+2)m_0\ell_+))$ choices by rounding, with the same estimate at the two ends even for $b=0$. At $1$ the resulting integer confines $\xi$ to an interval of fixed length. Writing $H_2$ for binary entropy in nats, the logarithm of the covering count is at most
\[
           O\big((\kappa+H_2(2\kappa))L+m_0+1\big),
\]
with constants independent of $m_0,\kappa$. This includes the choices of positions of at most $2\kappa L/m_0$ bad groups. Choose $\kappa$ small, then $m_0$, then $u,\delta$. This proves the lemma for the finite list of arms.
\end{proof}

\begin{lem}\label{decay}
Fix compact $K\subset\Om$ on which $dF_x$ has rank $r$, and constants $0<a_0<A_1<\infty$. There are $\delta,c>0$ such that, uniformly in $C\in\mathcal S$,
\[
 (\mu\times\pr_\omega)\left\{(x,\omega):x\in K,\
     \sup_{a_0 R\le|\xi|\le A_1R}
          |\widehat\sigma_\omega(C^{\mathsf T}dF_x^{\mathsf T}\xi)|>R^{-\delta}\right\}
              \ll R^{-c}.
\]
Here $x$ and $\omega$ are independent.
\end{lem}
\begin{proof}
For a unit row vector $v$, consider the $(r+1)$-minors of the matrix formed by adjoining $v$ to $dF_x$. At least one minor has analytic norm bounded away from zero uniformly in $v$, since by \eqref{rank} the restriction to $v^\perp$ has rank $r$ somewhere and the sphere is compact. By Lemma~\ref{sublevel},
\[
          \mu\{x\in K\mid\operatorname{dist}(v,\operatorname{row}(dF_x))\le u\}
                        \ll u^\alpha
\]
uniformly. All these minors are $O_K(u)$ on the indicated set.

Apply Lemma~\ref{ek} with $k\gamma<\alpha$ and $A_0$ sufficiently large. For each good calendar, largeness of the product forces the tested vector within $O(1)$ of one of at most $R^{k\gamma}$ specified vectors. Only vectors of norm comparable to $R$ need be considered, by uniform full rank on $K$ and invertibility of the states. Applying $C^{-\mathsf T}$ and normalizing gives a direction within $O(R^{-1})$ of the row space. The preceding estimate and a union bound prove the assertion.
\end{proof}

\section{Summing localized frequency bands}\label{bands}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $\phi$ be a Schwartz function on $\R^r$ whose Fourier transform is smooth, compactly supported and identically one near zero. Put
$\phi_N(y)=N^r\phi(Ny)$ and $\psi_N=\phi_{2N}-\phi_N$. Thus $\psi_N(y)=N^r\psi(Ny)$ with Fourier support in an annulus $a_0N\le|\xi|\le A_1N$. We will show on suitable product cylinders, for the normalized output law $\theta$, that
\begin{equation}\label{lp}
                      \|\theta*\psi_N\|_1\ll N^{-c'}
\end{equation}
for some $c'>0$ and all large dyadic $N$.

Take an exhaustion by compact subsets $K$ of the open full-rank locus, with interiors covering that locus. In one such $K$, take $\delta$ from Lemma~\ref{decay}, and fix $0<\eps<\min(\delta,r)$. Almost every point of its interior has
$D(dF_x)>r-\eps$ by \eqref{preserve} and Proposition~\ref{typical}. This is an open condition by Lemma~\ref{rates}. Use the original code grouped in $h$-blocks, with no replacement of translations, stopped from the identity at successive integer times. Almost every address mapping into $\Om$ eventually has its entire product cylinder in one of these open sets
\[
              \{x\in\operatorname{int}K:D(dF_x)>r-\eps\}.
\]
Take first such cylinders, fixing a witnessing $K$ for each. This is a countable partition up to null codes, since the partitions at successive times refine. Fix one initial cylinder with probability $p_0>0$ and compact image $K_0$ in this open set. Let $\theta$ be its conditional image law under $F$.

Set
\[
                    \tau=N^{-2/3},\qquad R=N\tau=N^{1/3}.
\]
Subdivide the initial cylinder by continuing the same stopping process from the root to time $-\log\tau$. The possible final states $C$ number at most a polynomial in $\log N$, by counting letter multiplicities. Each final cylinder has conditional input law
\[
                       z+\tau C Z,\qquad Z\sim\mu,
\]
with fresh independent tails. Take a representative $x$ in this cylinder by sampling its conditional input law independently of the fresh $Z$. Averaged over the final cylinders with their conditional weights, the law of $x$ is dominated by $p_0^{-1}\mu$.

Write $P=dF_x$. The affine approximation
\[
                 F(x)+P(z-x)+\tau PCZ
\]
has error $O(\tau^2)$ uniformly, by compactness in $\Om$. Replacing the true image by this approximation costs $O(N\tau^2)$ in the $L^1$ norm after convolution, by $\|\nabla\psi_N\|_1=O(N)$. Apply \eqref{split} to the fresh $Z$. By Lemma~\ref{decay} we may discard those $(x,\omega)$ for which the high-frequency factor is not small, at averaged mass $O(R^{-c_1})$ for some $c_1>0$. Indeed take the union over all polynomially many (in $\log N$) possible $C$, using the preceding domination and independence of the fresh calendar. No independence of $x$ and the final state is needed.

Also discard the part in Lemma~\ref{az}(2) with $b=\log R$ and $u=r-\eps$, applied to the compact family $\{dF_x:x\in K_0\}$, at expected mass $O(R^{-c_2})$. Each discard costs only a constant times its mass in $L^1$, by the uniform $L^1$ norm of the convolution kernel. For retained data put $\lambda=(PC)_*\nu_\omega^g$. By the ball bound,
\[
                  \int_{|\xi|\le A_1 R}|\widehat\lambda(\xi)|^2\,d\xi
                               \ll R^\eps .
\]
Indeed majorize the cutoff by a Gaussian and use Fourier inversion. On the physical side the kernel is $O(R^r\exp(-cR^2|y|^2))$, and each ball of radius $1/R$ has mass at most $R^{-r+\eps}$.

After convolution with $\psi_N$, the retained affine law at this cylinder, representative and calendar has squared $L^2$ norm bounded by
\[
           O\left(\tau^{-r}
           \int_{a_0 R\le|\xi|\le A_1 R}
                |\widehat\lambda(\xi)|^2
                |\widehat\sigma_\omega(C^{\mathsf T}P^{\mathsf T}\xi)|^2\,d\xi\right)
                 \ll \tau^{-r}R^{-2\delta+\eps}
\]
by Plancherel. Before convolution the law is supported in a ball of radius $O(\tau)$ about $F(x)$. On a suitably enlarged ball Cauchy--Schwarz therefore gives $L^1$ norm $O(R^{-\delta+\eps/2})$. Outside, rapid decay gives $O_A(R^{-A})$ for every $A>0$. This use of the volume of a \emph{single} cylinder's output ball precedes any summation over cylinders. Averaging by the triangle inequality and adding the discarded mass and Taylor error proves \eqref{lp}.

Finally $\|\theta*\psi_N\|_\infty\ll N^r$. Interpolation with \eqref{lp} gives summability over dyadic $N$ in $L^{1+\eta}$ for sufficiently small $\eta>0$. Telescoping the differences shows that $\theta*\phi_{2^j}$ converges in this space. Its distributional limit is $\theta$, giving the asserted density. The countable cylinder partition proves absolute continuity of the entire restricted image.
\end{proof}

\section{A weighted criterion and sharp thresholds off equality}\label{weights}
Write $s_i=s(\mu_i)$ and
\[
      r_F(V)=\max_{x\in\Om}\rk(dF_x|_V),\qquad
      L(V)=\max\Big\{\sum_{i\in I}s_i:
                       (\pi_V e_i)_{i\in I}\text{ linearly independent}\Big\},
\]
where $e_i$ are the coordinate unit vectors. The following relaxation allows partial rank defects.

\begin{thm}\label{weighted}
Let the product measure, domain and analytic map be as in Section~\ref{intro}. The conclusion of Theorem~\ref{main} holds upon replacing both \eqref{rank} and the total dimension hypothesis by
\begin{equation}\label{wcond}
             r_F(V)+L(V)>r
                      \qquad\text{whenever }r_F(V)<r .
\end{equation}
\end{thm}
\begin{proof}
Both $r_F$ and $L$ are lower semicontinuous on each Grassmannian. Thus the gap in \eqref{wcond} is bounded below by some $\gamma>0$. Also $r_F(V)=r$ for $V=E$ and for each hyperplane, since $L(V)\le\operatorname{codim}V$. This is all the rank information needed for Lemma~\ref{decay} and almost sure full differential rank.

By the proof of \eqref{preserve} we have, simultaneously as a rate bound for every fixed $V$,
\[
                D(\pi_V)\ge L(V)-O(\log(h+1)/h).
\]
Indeed before revealing the labels, condition on all coordinates outside a maximizing $I$. The remaining vector is read under an injective linear map $\pi_V C|_{\R^I}$, since $C$ is diagonal. The grid comparison cost can depend on $V,h$ but is bounded in $C$ and disappears on taking rates. The label and bit costs remain uniform in $V$. Fix $h$ so the loss is less than $\gamma/2$.

We explain the change to Proposition~\ref{typical}. Use the same contradiction construction through \eqref{tube}. Take a subsequence with fixed $d$ and $U_n\to U$. Necessarily $r_F(U)\le l$. Otherwise some $(l+1)$-minor in frames converging to a frame of $U$ has norm bounded away from zero, contradicting \eqref{tube} by exactly the sublevel argument there. For the same reason as before, for this sequence of planes the fine label recovers the natural grid on $\pi_{U_n} Z_n$ to bounded average ambiguity, so
\[
                 \overline A_{\pi_{U_n}}(n)\le sn+O(1).
\]
But $D(\pi_U)\ge L(U)-\gamma/2>r-l\ge s$. By lower semicontinuity and \eqref{low} on a compact tail of this convergent sequence, the left hand side is at least $u n-O(1)$ for some $u>s$. This contradiction proves the required full rate at typical differentials. All remaining arguments are unchanged.
\end{proof}

Here is a class where the criterion has an explicit finite form. Let $A$ be an $r\times k$ matrix of rank $r$ with columns $A_i$, and let $\varphi_i$ be non-affine real analytic functions on open intervals. On the product of those intervals take
\[
                    F(x)=\sum_i A_i\varphi_i(x_i).
\]
Denote by $A_S$ the submatrix on $S\subseteq\{1,\ldots,k\}$.

\begin{cor}\label{finite}
If
\begin{equation}\label{cuts}
         \rk A_S+\sum_{i\notin S}s_i>r
                        \qquad\text{for every }S\text{ with }\rk A_S<r ,
\end{equation}
then $F_*(\mu|_\Om)$ is absolutely continuous. If for some $S$ the left side is strictly less than $r$, then the image measure is singular. This applies in particular to joint arithmetic monomials
$\big(\prod_i X_i^{A_{ji}}\big)_{j=1}^r$ for positive inputs, by taking logarithms.
\end{cor}
\begin{proof}
Fix $V\le E$ and write $L_x=dF_x|_V$. Choose $x$ where this matrix and all matrices augmented by one column $A_i$ have maximal rank and all $\varphi_i''(x_i)\ne0$. This is possible by analyticity. Near $x$ let $S$ be the constant set of $i$ for which $A_i\in\operatorname{im} L_x$. For any $b$ equal to zero or to one of the $A_i$ with $i\in S$, each solution of $L_x v=b$ extends locally to a differentiable family of solutions by a nonsingular minor. Differentiating in $x_j$ gives $A_j\varphi_j''(x_j)v_j\in\operatorname{im}L_x$, hence $v_j=0$ for $j\notin S$. Thus $\ker L_x\subseteq V\cap\R^S$ and $L_x(V\cap\R^S)$ is exactly the span of the columns of $A_S$. It follows that
\[
              r_F(V)=\rk A_S+\dim V-\dim(V\cap\R^S).
\]
Choose a maximal independent subfamily of $(\pi_V e_i)_{i\notin S}$. It omits $\dim(V\cap\R^{S^c})$ indices, at most $\dim V-\dim(V\cap\R^S)$. As $s_i\le1$, this proves $r_F(V)+L(V)\ge \rk A_S+\sum_{i\notin S}s_i$. Now apply Theorem~\ref{weighted}.

Conversely, quotient the target by the span of $A_S$. The resulting map depends only on the other coordinates, whose product law is exact dimensional of dimension $\sum_{i\notin S}s_i$ by product balls. A locally Lipschitz image of a full-measure set of this dimension is null in the quotient when the strict reverse inequality holds. The inverse image of a null set under the linear quotient is null, proving singularity.
\end{proof}

\appendix
\section{A separate radial proof for homogeneous systems}\label{homog}

\begin{proof}[Proof of Lemma~\ref{homrad}]
Write $L$ for the planar attractor and $\mu$ for its equal-weight law.
Suppose the
maps are $z\mapsto a_i+\lambda z$, $1\le i\le N$. By strong separation
\[
 S=\frac{\log N}{\log(1/\lambda)}>1,\qquad
 \mu(B(z,r))\lesssim r^S .
\]
The proof consists of a linear estimate and a passage to a fixed center.

\subsection*{A summable difference of smooth approximations}
Let $P_e z=\langle e,z\rangle$ for a unit vector $e$. Choose an even,
nonnegative $\varphi\in C_c^\infty(\R)$ of integral one and put
$\varphi_t(x)=t^{-1}\varphi(x/t)$ and
$\psi_t=\varphi_t-\varphi_{2t}$. We claim that outside a set of
directions of Hausdorff dimension zero,
\begin{equation}\label{smooth}
        \|\psi_t*(P_e)_*\mu\|_1\le C_e\,t^{\alpha_e}
          \qquad(0<t\le1),\qquad\alpha_e>0 .
\end{equation}

Take $k$ with $(1-1/k)S>1$. In the random series
$\sum_{n\ge0}\lambda^n a_{i_n}$ split off the terms with $k\mid n$,
giving independent laws $\sigma,\tau$ with $\mu=\sigma*\tau$.
Both have ratio $\lambda^k$. The remaining law $\tau$ has
$N^{k-1}$ equiprobable choices per block and still satisfies strong
separation. Indeed, filling each missing position with the same fixed
digit translates its support by a constant and puts its first-level
pieces into distinct level-$k$ pieces of $L$.

Shmerkin and Solomyak \cite[Theorem B(i)]{SS} imply that outside a
zero-dimensional set of $e$, the law $(P_e)_*\tau$ has a density
$h_e\in L^q$, with $q=q(e)>1$. By compact support take $q\le2$.
Also, outside a zero-dimensional set,
$\sigma_e=(P_e)_*\sigma$ satisfies
\[
 |\widehat{\sigma_e}(\xi)|\lesssim_e(1+|\xi|)^{-\beta_e},
                     \qquad\beta_e>0 .
\]
For clarity, use \cite[Proposition 3.1]{SS} with a noncollinear
triple of digits. Such a triple exists since $S>1$. Omit the finitely
many directions with a repeated projected digit. On each ordering
arc write $b_i<b_j<b_l$ for the three projected digits. The parameter
$(b_l-b_i)/(b_j-b_i)$ is a nonconstant projective coordinate with
locally Lipschitz inverse. The slice at $\lambda^k$ of the exceptional
parameter set in that proposition has dimension zero, as does
its inverse image under this coordinate.

Since $|\widehat{\psi_t}(\xi)|\lesssim\min(1,t|\xi|)$, the operator
of convolution by $\psi_t*\sigma_e$ has $L^2$ norm
$O_e(t^{\min(1,\beta_e)})$ by Plancherel, and $L^1$ norm at most two.
Interpolation at $q$, application to $h_e$, and H\"older's inequality
on a fixed bounded support prove \eqref{smooth}. For a fixed nonzero
multiple of $P_e$ the same estimate holds with a changed constant,
by dilation and the trivial bound at large scales.

\subsection*{Passing to the angular observation}
Fix $c$ and take one compact cylinder $B$ away from $c$ in a smooth
angular chart $g(z)=\arg(z-c)$. The center is null and countably
many such cylinders cover its complement in $L$. A sector of angle
$r$ on a bounded set lies in $O_c(1/r)$ balls of radius $O_c(r)$.
The Frostman estimate bounds its mass by $O_c(r^{S-1})$. In particular
the direction distribution gives zero mass to every zero-dimensional
set. Since $Dg_z$ is a nonzero multiple of projection perpendicular
to $z-c$, \eqref{smooth} applies to $Dg_z$ at almost every $z\in B$.

For integers $M\ge1$ put
\[
 G_M=\{z\in B\mid\|\psi_t*(Dg_z)_*\mu\|_1\le M t^{1/M}
                      \ \text{for all }0<t\le1\}.
\]
For each fixed $t$ the norm is continuous in $z$ by continuity of
translations in $L^1$ and compact support. Hence these are increasing
closed sets whose union has full mass in $B$. This also removes any
need for a measurable choice of exponents.

Fix $G=G_M$. Take $t_n=2^{-n}$ and
\[
 m_n=\left\lceil\frac{2n\log2}{3\log(1/\lambda)}\right\rceil,
 \qquad r_n=\lambda^{m_n}\asymp t_n^{2/3}.
\]
For all large $n$, the level-$m_n$ cylinders meeting $G$ lie in $B$
and $t_n\le r_n$. Let $U_n$ be their union and set
$\nu_n=g_*(\mu|_{U_n})$. Then $U_n\downarrow G$. In each retained
cylinder $Q=b+r_nL$ choose $z\in Q\cap G$. The normalized restriction
to the \emph{whole} cylinder is the image of $\mu$ by $y\mapsto b+r_ny$.
Uniformly for $y\in L$,
\[
       g(b+r_ny)=\text{constant}+r_n Dg_z(y)+O_B(r_n^2).
\]
The first-order term after convolution with $\psi_{t_n}$ has $L^1$
norm at most $M(t_n/r_n)^{1/M}$ by scaling. The remainder costs
$O_B(r_n^2/t_n)$ by
$\|\psi_t(\cdot-h)-\psi_t\|_1\le |h|\|\psi_t'\|_1$.
Multiplying by the cylinder masses and adding gives
\[
       \|\psi_{t_n}*\nu_n\|_1\lesssim_{B,M}
                        t_n^{1/(3M)}+t_n^{1/3}.
\]

The conditioning in this argument is important. Cutting a cylinder
down to $Q\cap G$ at the outset would destroy the copy of $\mu$ used
in \eqref{smooth}. Keeping whole cylinders gives decreasing
measures, so that $\sum_n\|\nu_{n-1}-\nu_n\|_{\rm TV}\le1$.
Consequently
\[
 \|\varphi_{t_n}*\nu_n-\varphi_{t_{n-1}}*\nu_{n-1}\|_1
 \le \|\psi_{t_n}*\nu_n\|_1+\|\nu_{n-1}-\nu_n\|_{\rm TV}
\]
is summable. The smoothed laws converge in $L^1$, and their weak
limit is $g_*(\mu|_G)$. Letting $M$ increase and using the countable
chart cover proves absolute continuity for the given center.
\end{proof}

\section*{Proof sources}
\addcontentsline{toc}{section}{Proof sources}
The companion Lean files follow the
\proofsrc{papers/multiplicative-convolutions/COVERAGE.md}{analytic theorem index}
and the
\proofsrc{formal/MultiplicativeConvolutions/OriginalRadialDirection.lean}{fixed-center projection proof}
of \cite{Base}. In the four-corner supplement the statements
\texttt{sharp\_angles} and \texttt{uniform\_slopes} correspond to
Theorem~\ref{corners} and Proposition~\ref{swap}, with
\texttt{mixed\_angles}, \texttt{last\_angle} and \texttt{local\_zero}
giving the regional conclusions. The files use the direct proof of
Proposition~\ref{ribbon}. The criterion for a general homogeneous
planar set and the argument of Appendix~\ref{homog} are separate
mathematical proofs outside this formalization.

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright
\bibitem{ARHW} A.~Algom, F.~Rodriguez Hertz and Z.~Wang,
\href{https://arxiv.org/abs/2609.36035}{Absolutely continuous convolutions and projections of fractal measures}, 2026.
\bibitem{Base} AxelHu, with Dot,
\href{https://github.com/AxelHu/math-research/blob/00f485bc6e1b5adb3c359e3415c59ddf3c77cc83/papers/multiplicative-convolutions/paper.pdf}{Absolute continuity of arithmetic products of self-similar measures}, preprint, 2026.
\bibitem{EO} A.~Hu,
\href{https://github.com/AxelHu/exact-overlaps/blob/1585e00d322f1ed7742d7a585b2e1c9f6f0dcb9f/paper/main.pdf}{Exact overlaps and full slices for self-similar sets and measures in Euclidean space}, preprint, 2026.
\bibitem{OP} AxelHu, with Dot,
\href{https://github.com/AxelHu/math-research/blob/00f485bc6e1b5adb3c359e3415c59ddf3c77cc83/papers/orbit-images/paper.pdf}{Linear and real analytic images of self-similar measures}, companion preprint, 2026.
\bibitem{BY} A.~Banaji and H.~Yu,
\href{https://doi.org/10.1007/s42543-026-00134-5}{Fourier transform of nonlinear images of self-similar measures: quantitative aspects}, Peking Math. J. (2026),
\href{https://arxiv.org/abs/2503.07508}{arXiv:2503.07508}.
\bibitem{Barany} B.~B\'ar\'any,
\href{https://arxiv.org/abs/1503.00891}{On some non-linear projections of self-similar sets in $\R^3$}, \arX{1503.00891}.
\bibitem{Eroglu} K.~I.~Ero\u{g}lu,
\href{https://arxiv.org/abs/math/0610891}{On the arithmetic sums of Cantor sets}, \arX{math/0610891}.
\bibitem{FF} \'A.~Farkas and J.~M.~Fraser,
\href{https://arxiv.org/abs/1411.0867}{On the equality of Hausdorff measure and Hausdorff content}, \arX{1411.0867}.
\bibitem{FH} D.-J.~Feng and H.~Hu,
\href{https://arxiv.org/abs/1002.2036}{Dimension theory of iterated function systems}, Comm. Pure Appl. Math. \textbf{62} (2009), 1435--1500.
\bibitem{Hutchinson} J.~E.~Hutchinson,
\href{https://maths-people.anu.edu.au/~john/Assets/Research\%20Papers/fractals_self-similarity.pdf}{Fractals and self-similarity}, Indiana Univ. Math. J. \textbf{30} (1981), 713--747.
\bibitem{JS1} X.~Jin and T.~Sahlsten,
\href{https://arxiv.org/abs/2609.29301v2}{Absolute continuity of projections and dimension conservation for self-similar sets and measures}, 2026.
\bibitem{JS2} X.~Jin and T.~Sahlsten,
\href{https://arxiv.org/abs/2611.12607}{Diophantine conditions for absolute continuity of projections for self-similar measures}, 2026.
\bibitem{KK} S.~Kittle and C.~Kogler,
\href{https://arxiv.org/abs/2610.10511}{The exact overlaps conjecture for self-similar measures on the real line}, 2026.
\bibitem{Lang} U.~Lang,
\href{https://people.math.ethz.ch/~lang/rect_notes.pdf}{Notes on rectifiability}, version of 15 December 2023.
\bibitem{Liang} C.-W.~Liang,
\href{https://arxiv.org/abs/2609.04684}{On the Hausdorff measure of projections of self-similar sets}, \arX{2609.04684}.
\bibitem{Mattila} P.~Mattila,
\href{https://mat.uab.cat/pubmat/fitxers/download/FileType\%3Apdf/FolderName\%3Av48\%281\%29/FileName\%3A48104_01.pdf\#page=37}{Hausdorff dimension, projections, and the Fourier transform}, Publ. Mat. \textbf{48} (2004), 3--48.
\bibitem{O} OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-entropy-rate-dimension-formula-for-self-similar-measures-on-the-line-September-24-2026/main.pdf}{The entropy-rate dimension formula for self-similar measures on the line}, 2026.
\bibitem{PSS} Y.~Peres, K.~Simon and B.~Solomyak,
\href{https://doi.org/10.1007/BF02773577}{Self-similar sets of zero Hausdorff measure and positive packing measure}, Israel J. Math. \textbf{117} (2000), 353--379.
\bibitem{SS} P.~Shmerkin and B.~Solomyak,
\href{https://arxiv.org/abs/1406.0204}{Absolute continuity of self-similar measures, their projections and convolutions}, Trans. Amer. Math. Soc. \textbf{368} (2016), 5125--5151.
\bibitem{Vis} K.~Simon and B.~Solomyak,
\href{https://arxiv.org/abs/math/0510342}{Visibility for self-similar sets of dimension one in the plane}, \arX{math/0510342}.
\end{thebibliography}
\end{document}